\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,hmargin=30mm,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\AtBeginDocument{%
  \begingroup
    \normalfont\normalsize
    \global\normalparindent=4\fontdimen2
  \endgroup
  \parindent=\normalparindent
  \listparindent=\normalparindent
}
\setlist{listparindent=\normalparindent}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\setlist[itemize]{leftmargin=1.8em}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}.}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\makeatletter
\@ifundefined{subjclassname@2020}
  {\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\AtBeginDocument{{\small\check@mathfonts}}
\makeatother

\newcommand{\CC}{\mathbb C}
\newcommand{\PP}{\mathbf P}
\newcommand{\OO}{\mathcal O}
\newcommand{\II}{\mathcal I}
\newcommand{\GG}{\mathcal G}
\newcommand{\FF}{\mathcal F}
\newcommand{\mm}{\mathfrak m}
\newcommand{\wtX}{\widetilde X}
\newcommand{\Cech}{\v Cech}
\newcommand{\stag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{\texttt{#1}}}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\im}{im}

\hypersetup{pdfsubject={Intersection theory and positivity of normal bundles},
  pdfkeywords={Hartshorne's intersection conjecture, ample normal bundle, nef normal bundle, infinitesimal neighborhoods},
  pdftitle={Hartshorne's intersection conjecture for subvarieties with ample normal bundles},
  pdfauthor={Xueyuan Wan}}
\title[Hartshorne's intersection conjecture]
{Hartshorne's intersection conjecture for subvarieties with ample normal bundles}
\author{Xueyuan Wan}
\address{Xueyuan Wan: Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing 400054, China}
\email{xwan@cqut.edu.cn}
\date{\today}

\usepackage{tikz}
\begin{document}
\begin{abstract}
We prove that two smooth subvarieties of a smooth complex projective variety must meet if the sum of their dimensions is at least the dimension of the ambient variety, one normal bundle is ample, and the other is nef. In particular, this proves Hartshorne's intersection conjecture for smooth complex projective varieties.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Two closed subvarieties of projective space must meet if the sum of their dimensions is at least the dimension of the space. The same conclusion need not hold on an arbitrary projective variety. For example, two distinct fibers of the first projection
\(\PP^1\times\PP^1\to\PP^1\) are disjoint curves on a surface. Each fiber has trivial normal bundle. Hartshorne asked whether the dimension bound suffices when both normal bundles are ample.

Throughout the paper a variety is an integral separated scheme of finite type over \(\CC\), and subvarieties are nonempty and closed. For a smooth subvariety \(W\) of a smooth variety \(X\), let \(\II_W\) be its ideal sheaf and let
\[
 N_{W/X}=(\II_W/\II_W^2)^\vee
\]
be its normal bundle, where \({}^\vee\) denotes the dual. We use the quotient convention for projective bundles. Thus \(\PP(E)\) parametrizes one-dimensional quotients of the fibers of a vector bundle \(E\), and \(\OO_{\PP(E)}(1)\) is the tautological quotient line bundle. We call \(E\) \emph{ample} or \emph{nef} if this line bundle is ample or nef, respectively \cite{Har66,Laz04}. A line bundle on a projective variety is ample if a positive power is very ample, and nef if it has nonnegative degree on every integral curve.

We state Hartshorne's intersection conjecture for smooth complex projective varieties. See also \cite[Conjecture~1.1]{Pet09} and \cite[p.~2461, Conjecture~B]{Ott16}.

\begin{conjecture}[Hartshorne, {\cite[Chapter~III, Conjecture~4.5]{Har70}}]\label{conj:H}
Let \(Y\) and \(Z\) be smooth connected subvarieties of a smooth complex projective variety \(X\). Suppose that \(N_{Y/X}\) and \(N_{Z/X}\) are ample. If
\[
 \dim Y+\dim Z\geq \dim X,
\]
then \(Y\cap Z\neq\varnothing\).
\end{conjecture}

We prove that one of the two ampleness assumptions can be replaced by nefness.

\begin{theorem}\label{thm:main}
Let \(Y\) and \(Z\) be smooth connected subvarieties of a smooth complex projective variety \(X\). Assume that \(N_{Y/X}\) is ample and \(N_{Z/X}\) is nef. Then
\[
 \dim Y+\dim Z\geq\dim X
 \quad\Longrightarrow\quad Y\cap Z\neq\varnothing .
\]
\end{theorem}

Since every ample vector bundle is nef, Theorem~\ref{thm:main} settles Hartshorne's intersection conjecture (Conjecture~\ref{conj:H}). The two fibers above show that nefness of both normal bundles does not suffice. The dimension bound is also sharp. Two skew lines in \(\PP^3\) are disjoint, and each has normal bundle \(\OO_{\PP^1}(1)^{\oplus 2}\) since it is the complete intersection of two planes.

\subsection{Background and motivation}
Hartshorne posed the intersection question together with a question about moving cycles \cite[Chapter~III, Conjectures~4.4 and~4.5]{Har70}. Assume that \(N_{Y/X}\) is ample and that \(e=\dim Y+\dim Z-\dim X\geq0\). Suppose that a positive multiple \(bZ\) belongs to a connected algebraic family of effective cycles covering \(X\). Choose a member \(W\) whose support meets \(Y\), and let \(h\) be a hyperplane class on \(X\). Numerical equivalence in the family and the positivity theorem of Fulton and Lazarsfeld \cite[Theorem~1(B) and pp.~99--100]{FL82} give
\[
 b\,\deg([Y]\cdot[Z]\cdot h^e)
   =\deg([Y]\cdot[W]\cdot h^e)>0 .
\]
Indeed, applied with \(h|_Y\), their theorem gives a positive contribution from each component of \(W\) meeting \(Y\). Thus \(Y\) meets \(Z\). On a homogeneous variety one can move \(Z\) by automorphisms. In this case Fulton and Lazarsfeld \cite[Corollary~3]{FL82}, extending an earlier result of L\"ubke \cite{Lub80}, showed that ampleness of one normal bundle suffices. They also disproved the proposed moving property in general, using the zero section in the total space of an ample vector bundle constructed by Gieseker \cite{Gie71}. See \cite[p.~100]{FL82} and \cite[Example~6.3.17]{Laz04}.

For curves on smooth projective varieties of dimension at least two, Ottem \cite[Theorem~2]{Ott16} proved that the class of a smooth curve with ample normal bundle lies in the interior of the closed cone generated by effective curve classes. Wu \cite[Theorem~1.4]{Wu26} showed that every movable curve class is a limit of positive multiples of classes of smooth curves with ample normal bundle. The approximating curves may vary, whereas the intersection question concerns two fixed subvarieties.

For \(\dim Y+\dim Z=\dim X\), Barlet's criterion \cite[Proposition~3.1]{Pet09} assumes that \(N_{Y/X}\) is ample and \(N_{Z/X}\) is Griffiths positive. It gives \(Y\cap Z\ne\varnothing\) if an effective divisor on \(Y\) belongs to an irreducible family of cycles in \(X\) with some member meeting \(Z\). This method was developed by Barlet \cite{Bar87}, Barlet, Peternell and Schneider \cite{BPS90}, and Barlet, Doustaing and Magn\'usson \cite{BDM94}. In the last paper the authors proved Conjecture~\ref{conj:H} when \(X\) is a smooth hypersurface in projective space. Peternell \cite[Theorems~2.1 and~3.6]{Pet09} surveyed the known cases and proved that for each \(X\) there is a countable union \(S\) of proper closed subvarieties of \(X\) such that Conjecture~\ref{conj:H} holds whenever \(Y\) contains a point of \(X\setminus S\). For a given pair, however, both subvarieties may be contained in \(S\).

\subsection{The two divisor cases}
Assume \(\dim Y+\dim Z\geq\dim X\). We may take \(Y\) and \(Z\) to be proper subsets of \(X\), since otherwise Theorem~\ref{thm:main} is immediate. Both divisor cases follow from earlier work. Suppose first that \(Y\) is a divisor. Since \(\OO_X(Y)|_Y=N_{Y/X}\) is ample, \(Y\) is big by Voisin's lemma \cite[Lemma~2.3]{Voi10}. Here a line bundle \(A\) on a projective variety \(W\) of dimension \(e\) is big if
\(\limsup_{k\to\infty} k^{-e}\dim H^0(W,A^{\otimes k})>0\).
By Lau's restriction theorem \cite[Theorem~1.3 and the remark following Definition~4.4]{Lau19}, \(\OO_X(Y)|_Z\) is big, since \(Z\) is smooth and has nef normal bundle. If the two subvarieties were disjoint, this restriction would be trivial, which is impossible since \(\dim Z\geq 1\).

Suppose next that \(Z\) is a divisor. Then \(\OO_X(Z)\) has nonnegative degree on curves in \(Z\) by nefness of \(N_{Z/X}\), and on all other curves by effectivity. If \(Y\) were disjoint from \(Z\), this nef line bundle would be trivial on \(Y\). Since \(\dim Y\geq1\), Ottem's theorem \cite[Theorem~1]{Ott16} would give \(Z\equiv 0\), contradicting the positive degree of \(Z\) in any projective embedding.

For a curve \(Y\) and a divisor \(Z\), Peternell \cite[Theorem~4.3]{Pet12} gave an argument particularly close to ours. Assuming that the two subvarieties are disjoint, he compared cohomology on \(X\setminus Y\) with cohomology on the successive infinitesimal neighborhoods of \(Z\). In this case \(\dim Z=\dim X-1\), so vanishing in degree \(\dim X\) gives surjectivity of restriction in degree \(\dim Z\). If \(Z\) has codimension at least two, the obstruction to surjectivity lies in degree \(\dim Z+1<\dim X\).

\subsection{Ampleness and cohomology of the complement}
Write \(r=\codim_X Y\), \(d=\dim Z\) and \(U=X\setminus Y\). Ottem's characterization of ample subschemes \cite[Theorem~5.4]{Ott12} shows that if \(Y\) is ample as a subscheme of \(X\), then its normal bundle is ample and
\[
 H^q(U,\FF)=0\qquad(q\geq r)
\]
for every coherent sheaf \(\FF\) on \(U\). Under this stronger hypothesis, every smooth \(Z\) of dimension \(d\geq r\) meets \(Y\), regardless of its normal bundle. Otherwise, the inclusion \(i:Z\hookrightarrow U\) would be a closed immersion. By the above vanishing and Serre duality one would then have
\[
 0=H^d(U,i_*\omega_Z)=H^d(Z,\omega_Z)
 \simeq H^0(Z,\OO_Z)^\vee\neq0,
\]
where \(\omega_Z\) is the canonical line bundle and \(\OO_Z\) is the structure sheaf. For related connectedness results under partial ampleness assumptions, see Halic \cite[Corollary~2.8]{Hal20}.

\subsection{The idea of the proof}
Ampleness of \(N_{Y/X}\) alone does not imply this vanishing. Blow up \(\PP^2\) at a point and let \(Y\) be the inverse image of a line avoiding that point. Then \(N_{Y/X}\simeq\OO_{\PP^1}(1)\), yet the exceptional curve \(i:C\hookrightarrow U\) satisfies \(H^1(U,i_*\omega_C)\simeq\CC\). Since \(N_{C/X}\simeq\OO_{\PP^1}(-1)\), this example also illustrates the role of the second normal bundle.

Suppose that \(Y\) and \(Z\) are disjoint. Then every infinitesimal neighborhood
\(Z_m=V(\II_Z^m)\) lies in \(U\). Fix a very ample line bundle \(H\) on \(X\). Suppressing restrictions, we obtain for all sufficiently large \(a\)
\[
 \dim_{\CC} H^q(U,H^{-a})<\infty\quad(q\geq r),
 \qquad
 H^q(Z_m,H^{-a})=0\quad(q<d,\ m\geq1).
\]
The first estimate is due to Hartshorne \cite[Corollary~5.5]{Har68}. The second follows from a vanishing theorem for symmetric powers of a nef bundle. Here \(a\) can be chosen independently of \(m\).

Since \(d\geq r\), the second estimate gives vanishing in every degree below \(r\). Let \(T=\Spec R\) be an affine scheme of finite type over \(\CC\). For a coherent sheaf on \(U\times T\) flat over \(U\), we choose a surjection from a finite sum of pullbacks of \(H^{-a}\) and repeat the construction with the kernel, choosing \(a\) sufficiently large at each step. The first estimate and a descending induction show that the \(r\)-th cohomology of the \(r\)-th kernel is finite over \(R\). The first \(r\) connecting maps take global sections to this module. On every \(Z_m\times T\) the presentations remain exact by flatness, and the corresponding connecting maps are injective by the second estimate. A section killed by the composite on \(U\times T\) therefore restricts to zero on all \(Z_m\times T\). Thus the image of simultaneous restriction is a finite \(R\)-module.

We choose \(T\) to be an affine open subset of the blowup of \(X\) along \(Y\). On \(T\) the inverse image of \(Y\) is a nonempty divisor given by a single equation \(f=0\), and \(T\) meets \(Z\). The graph of the blowup map over \(U\) gives a sheaf whose global sections form the localization \(R[1/f]\). Since these sections are determined by their restrictions to all orders along \(Z\), finite generation of the image would give a uniform bound on the powers of \(f\) needed in their denominators. This is impossible, since \(1/f^k\) is a global section for every \(k\geq1\).

Peternell \cite[Question~4.9 in the preprint]{Pet12} asked whether every compact subvariety with nef normal sheaf in a \(q\)-convex complex manifold has dimension at most \(q-1\). A complex manifold of dimension \(n\) is \(q\)-convex if it admits a smooth exhaustion function whose Levi form has at least \(n-q+1\) positive eigenvalues outside a compact set. For \(U=X\setminus Y\) with \(N_{Y/X}\) ample, Theorem~\ref{thm:main} gives the bound \(\dim Z\leq r-1\) for any smooth projective \(Z\subset U\) with nef normal bundle. The proof uses algebraic cohomology on \(U\) and requires no analytic convexity assumption. In fact, the \(r\)-convexity of \(U\) predicted by the Hartshorne--Schneider conjecture can fail. Liu and Wan \cite[Theorem~1.2(2)]{LW26} constructed smooth surfaces with ample normal bundle in smooth projective fourfolds such that the complements of the surfaces are not \(2\)-convex.

Sections~\ref{sec:estimates} and~\ref{sec:image} establish the cohomological estimates and the restriction result, respectively. Section~\ref{sec:graph} proves Theorem~\ref{thm:main}. Appendix~\ref{sec:appendix} gives a second proof of the restriction result that removes the flatness hypothesis.

\section{Cohomology of the complement and of infinitesimal neighborhoods}\label{sec:estimates}

Retain the notation of Theorem~\ref{thm:main}. In this section we continue to assume that both subvarieties are proper subsets of \(X\), but we do not assume that they are disjoint. Set
\[
 n=\dim X,\qquad r=n-\dim Y,\qquad d=\dim Z,\qquad c=n-d.
\]
Thus \(r,c\geq1\), and the dimension assumption reads \(d\geq r\). Write \(U=X\setminus Y\) and denote by \(Z_m\) the closed subscheme of \(X\) defined by \(\II_Z^m\) for \(m\geq1\). In particular, \(Z_1=Z\).

For a line bundle \(A\) we write \(A^a=A^{\otimes a}\) for \(a\geq0\) and \(A^{-a}=(A^\vee)^a\). For a sheaf \(\FF\) on a scheme \(S\), \(H^q(S,\FF)\) denotes its algebraic sheaf cohomology. We use the same letter for a line bundle and its restriction when the base is clear. Write \(\omega_S\) for the canonical line bundle of a smooth variety \(S\). For a vector bundle \(E\), \(\det E\) is its top exterior power and \(\Sym^k E\) its \(k\)-th symmetric power.

\subsection{Finiteness on the complement}
We need only the line bundle case of Hartshorne's finiteness theorem. See also Lazarsfeld \cite[Remark~6.3.16]{Laz04} and Halic \cite[Theorem~2.1(ii)(a)]{Hal19}. We recall the argument to see how the codimension determines the range of degrees in the theorem.

\begin{lemma}[{\cite[Corollary~5.5]{Har68}}]\label{lem:F}
If \(N_{Y/X}\) is ample, then for every line bundle \(A\) on \(X\),
\begin{equation}\label{eq:F}
  \dim_{\CC} H^q(U,A|_U)<\infty\qquad(q\geq r).
\end{equation}
\end{lemma}

\begin{proof}
Let \(N=N_{Y/X}\), and let \(\pi:\wtX=\operatorname{Bl}_Y X\to X\) be the blowup of \(X\) along \(Y\). Write \(D=\pi^{-1}(Y)\) for the scheme-theoretic inverse image. Since \(Y\) and \(X\) are smooth, the embedding is regular. Thus the ideal of the center is locally generated by a regular sequence of length \(r\), and its associated graded algebra is the symmetric algebra of \(\II_Y/\II_Y^2=N^\vee\). Reducing the graded algebra defining the blowup modulo the ideal of the center gives this associated graded algebra. Hence the inverse image of the center is its relative Proj. The blowup is an isomorphism off the center. Thus one has
\[
 p:D=\PP(N^\vee)\longrightarrow Y,\qquad
 \OO_D(D)=\OO_D(-1),\qquad
 \wtX\setminus D\simeq U .
\]
Here \(D\) is an effective Cartier divisor. Its ideal sheaf restricts to the tautological quotient line bundle on the projective bundle, so the second equality follows by dualizing. For \(r=1\) the ideal of the center is invertible, so the blowup is the identity and \(D=Y\). See \cite[Chapter~II, \S\S7--8]{Har77} and \cite[Tags \stag{0E9J}, \stag{063L}, \stag{063M} and \stag{02OS}]{Stacks}.

We first compute the higher direct images \(R^i p_*\OO_D(-k)\) for \(k\geq r\). The cohomology of \(\OO_{\PP^{r-1}}(-k)\) vanishes outside degree \(r-1\). On each open set over which \(N\) is trivial, the higher direct images are the tensor products of the structure sheaf with these cohomology groups. Hence only \(R^{r-1}p_*\) can contribute. Taking determinants in the relative Euler sequence, we obtain
\(\omega_{D/Y}=\OO_D(-r)\otimes p^*(\det N)^\vee\), where \(\omega_{D/Y}\) is the determinant of the relative cotangent bundle. By relative Serre duality one has
\begin{align*}
 \big(R^{r-1}p_*\OO_D(-k)\big)^\vee
 &\simeq p_*\big(\OO_D(k)\otimes\omega_{D/Y}\big)\\
 &\simeq p_*\OO_D(k-r)\otimes(\det N)^\vee\\
 &\simeq \Sym^{k-r}(N^\vee)\otimes(\det N)^\vee .
\end{align*}
In the second isomorphism we substitute the above expression for the relative canonical bundle and apply the projection formula. The last isomorphism follows from the projective bundle formula. Over \(\CC\), the symmetrizing operator on a tensor power is the average over all permutations of the factors. Since transposition replaces each permutation by its inverse, the dual operator is again the symmetrizing operator. This identifies \((\Sym^j E^\vee)^\vee\) with \(\Sym^j E\) for any vector bundle \(E\) and \(j\geq0\). Dualizing the preceding calculation, we obtain
\begin{equation}\label{eq:negative}
 R^i p_*\OO_D(-k)\simeq
 \begin{cases}
  \Sym^{k-r}N\otimes\det N &\text{if }i=r-1,\\
  0 &\text{otherwise}.
 \end{cases}
\end{equation}
For \(r=1\) the nonzero term is \(N^k\), as required. For \(r\geq2\) the direct image calculation is also given in \cite[Tag \stag{01XX}]{Stacks}.

Fix \(q\geq r\) and take \(k\geq r\). By \eqref{eq:negative} and the projection formula, the Leray spectral sequence has at most one nonzero row. Hence we obtain
\begin{align}
 &H^q\big(D,p^*(A|_Y)\otimes\OO_D(-k)\big)\notag\\
 &\hspace{1cm}\simeq H^{q-r+1}\big(Y,A|_Y\otimes\det N\otimes\Sym^{k-r}N\big).
 \label{eq:leray}
\end{align}
Consider now the other projective bundle \(u:\PP(N)\to Y\). For \(j\geq0\), one has
\(u_*\OO_{\PP(N)}(j)=\Sym^jN\) and the higher direct images vanish. Applying the projection formula and the Leray spectral sequence again, we identify the group on the right of \eqref{eq:leray} with
\[
 H^{q-r+1}\big(\PP(N),u^*(A|_Y\otimes\det N)\otimes\OO_{\PP(N)}(k-r)\big).
\]
The cohomological degree \(q-r+1\) is positive even when \(q=r\). Since \(\OO_{\PP(N)}(1)\) is ample, it follows from Serre vanishing \cite[Chapter~III, Theorem~5.2]{Har77} that this group is zero for all sufficiently large \(k\).

Set \(L_k=\pi^*A\otimes\OO_{\wtX}(kD)\). The exact sequence of the Cartier divisor \(D\), tensored with \(L_k\), reads
\[
 0\longrightarrow L_{k-1}\longrightarrow L_k
 \longrightarrow p^*(A|_Y)\otimes\OO_D(-k)\longrightarrow0 ,
\]
where the last term is viewed as a sheaf on \(\wtX\). In the long exact cohomology sequence the map
\[
 H^q(\wtX,L_{k-1})\longrightarrow H^q(\wtX,L_k)
\]
is followed by the cohomology group on the divisor computed above. This group vanishes for every \(k\) beyond some fixed \(k_0\), so the map is surjective for all such indices. Representing each element of the direct limit at a sufficiently large index and lifting successively, we see that the direct limit is a quotient of \(H^q(\wtX,L_{k_0})\), which is finite dimensional by projectivity.

It remains to identify this direct limit. Let \(j:U\hookrightarrow\wtX\) be the open immersion given by the blowup. Fix an affine open set on which \(D\) has equation \(g=0\) and \(\pi^*A\) is trivial. Its inverse image under \(j\) is a principal affine open. Each successive twist by the divisor allows one more factor of \(g\) in the denominator. Taking the union over all nonnegative twists thus gives all sections on the inverse image. Hence
\[
 j_*(A|_U)=\varinjlim_{k\geq0} L_k .
\]
Since such affine open sets cover the blowup, \(j\) is affine. Take a finite affine cover of \(\wtX\). Its finite intersections are affine by separatedness and hence have affine inverse images. The two covers therefore compute cohomology, and by the definition of direct image their \Cech{} complexes agree. Taking sections on each affine intersection commutes with filtered direct limits, as do finite direct sums. By exactness of filtered direct limits we may then pass to the limit in cohomology. We obtain
\[
 H^q(U,A|_U)\simeq H^q(\wtX,j_*(A|_U))
 \simeq\varinjlim_{k\geq0} H^q(\wtX,L_k).
\]
This proves \eqref{eq:F}.
\end{proof}

\subsection{A uniform bound for all infinitesimal neighborhoods}
The following lemma specializes the vanishing theorems cited in its statement to the case of a single nef vector bundle. Earlier results in this direction are due to Griffiths \cite[Theorem~G]{Gri69} and Schneider \cite[Theorem~2.4]{Sch84}. In Manivel's notation, one takes the holomorphic degree to be \(\dim Z\) and uses one symmetric power and no exterior powers. See also \cite[Theorem~7.3.1 and Variant~7.3.2]{Laz04}. We include a proof to show how the determinant twist arises.

\begin{lemma}[{\cite[Theorem~A]{Man97}, \cite[Theorem~6.2(4)]{LSY13}}]\label{lem:van}
Let \(E\) be a nef vector bundle of positive rank on a smooth complex projective variety \(Z\), and let \(L\) be an ample line bundle on \(Z\). For every \(k\geq0\) and every \(i>0\),
\[
 H^i\big(Z,\omega_Z\otimes\Sym^k E\otimes\det E\otimes L\big)=0 .
\]
\end{lemma}

\begin{proof}
Set \(c=\operatorname{rank} E\) and \(P=\PP(E)\). Let \(p:P\to Z\) be the projection and let \(\xi=\OO_P(1)\). In the relative Euler sequence
\[
 0\longrightarrow\Omega^1_{P/Z}
 \longrightarrow p^*E\otimes\xi^{-1}
 \longrightarrow\OO_P\longrightarrow0
\]
the quotient is the trivial line bundle. Thus the sheaf \(\Omega^1_{P/Z}\) of relative differentials has the same determinant as the middle term, namely \(p^*\det E\otimes\xi^{-c}\). Taking determinants in the cotangent sequence of \(p\) and substituting this expression, we obtain
\begin{equation}\label{eq:omega}
 \omega_P=p^*\omega_Z\otimes\det\Omega^1_{P/Z}
       \simeq p^*(\omega_Z\otimes\det E)\otimes\xi^{-c}.
\end{equation}

We claim that \(A_k=\xi^{c+k}\otimes p^*L\) is ample for every \(k\geq0\). The line bundle \(\xi\) is nef by hypothesis and relatively ample for \(p\), that is, ample over each affine open subset of the base. For a sufficiently large positive integer \(b\), the line bundle \(\xi^c\otimes p^*L^b\) is ample by relative ampleness \cite[Tag \stag{0892}]{Stacks}. In the decomposition
\[
 A_0^b=(\xi^c\otimes p^*L^b)\otimes\xi^{c(b-1)}
\]
the first factor is ample and the second is nef, being a nonnegative power of a nef line bundle. Since tensoring with a nef line bundle preserves ampleness, the product is ample. Hence \(A_0\) is ample, and by the same argument so is \(A_k=A_0\otimes\xi^k\).

For \(k\geq0\) we have \(p_*\xi^k=\Sym^k E\) and \(R^j p_*\xi^k=0\) for \(j>0\). By the projection formula, the higher direct images still vanish after tensoring with the pullback of a line bundle. Applying Leray and then tensoring \eqref{eq:omega} with the ample line bundle constructed above, we obtain
\begin{align*}
 H^i\big(Z,\omega_Z\otimes\Sym^k E\otimes\det E\otimes L\big)
 &\simeq H^i\big(P,p^*(\omega_Z\otimes\det E\otimes L)\otimes\xi^k\big)\\
 &\simeq H^i(P,\omega_P\otimes A_k).
\end{align*}
The last group vanishes for \(i>0\) by Kodaira vanishing \cite{Kod53}, since \(P\) is smooth and projective.
\end{proof}

\subsection{Passing from the graded pieces to the neighborhoods}\label{sub:uniform}
We apply Lemma~\ref{lem:van} to the nef normal bundle \(E=N_{Z/X}\). Fix a very ample line bundle \(H\) on \(X\) and write \(H_Z=H|_Z\). There exists \(a_0\geq1\) such that
\[
 L_a=H_Z^a\otimes(\det E)^{-1}
\]
is ample for all \(a\geq a_0\). Indeed, all sufficiently high powers of \(H_Z\) tensored with the fixed line bundle \((\det E)^{-1}\) are very ample. For \(0\leq q<d\), we apply Serre duality on the smooth \(d\)-dimensional variety \(Z\). Since dualization commutes with symmetric powers over the complex numbers, we obtain
\begin{align}
 H^q\big(Z,H_Z^{-a}\otimes\Sym^k(E^\vee)\big)^\vee
 &\simeq H^{d-q}\big(Z,\omega_Z\otimes H_Z^a\otimes\Sym^k E\big)\notag\\
 &\simeq H^{d-q}\big(Z,\omega_Z\otimes\Sym^k E\otimes\det E\otimes L_a\big)\notag\\
 &=0\qquad(a\geq a_0,\ k\geq0).\label{eq:graded}
\end{align}
In the second isomorphism we have factored out the determinant of the normal bundle, leaving the ample line bundle defined above. The last equality follows from Lemma~\ref{lem:van} since \(d-q>0\). The choice of \(a_0\) depends only on the very ample line bundle and the determinant of the normal bundle and is therefore independent of \(k\).

For \(k\geq1\), the quotient map \(\OO_X/\II_Z^{k+1}\to\OO_X/\II_Z^k\) has kernel \(\II_Z^k/\II_Z^{k+1}\). Since the embedding is regular, one has
\[
 \II_Z^k/\II_Z^{k+1}\simeq\Sym^k(\II_Z/\II_Z^2)
 \simeq\Sym^k(E^\vee)
\]
by \cite[Tags \stag{063L} and \stag{063M}]{Stacks}. Here the second isomorphism follows from the definition of the normal bundle. Tensoring with the line bundle \(H^{-a}\) preserves exactness. On taking cohomology and identifying sheaves on closed subschemes with their direct images, we obtain the exact sequence
\[
 H^q\big(Z,H_Z^{-a}\otimes\Sym^k(E^\vee)\big)
 \longrightarrow H^q(Z_{k+1},H^{-a}|_{Z_{k+1}})
 \longrightarrow H^q(Z_k,H^{-a}|_{Z_k}).
\]
For \(q<d\) the group on the left vanishes by \eqref{eq:graded}, so the restriction map is injective. Since the case \(k=0\) of \eqref{eq:graded} gives the vanishing on \(Z_1=Z\), we obtain by induction on the order of the neighborhood
\begin{equation}\label{eq:V}
 H^q(Z_m,H^{-a}|_{Z_m})=0
 \qquad(a\geq a_0,\ m\geq1,\ 0\leq q<d).
\end{equation}
We have applied the duality and vanishing theorems only on the reduced variety \(Z\) and the projective bundle \(P\). The argument on the possibly nonreduced schemes \(Z_m\) uses just the displayed exact sequence.

\section{Simultaneous restriction of sections}\label{sec:image}

In the cycle space argument of Barlet, Doustaing and Magn\'usson, restriction to successive infinitesimal neighborhoods controls the Taylor coefficients of functions obtained by integration over cycles. See \cite{BDM94} and \cite[p.~35, Theorem~13 and its application]{Bar99}. In Peternell's proof for a curve and a divisor \cite[Theorem~4.3]{Pet12}, the dimensions of certain cohomology groups of the neighborhoods are uniformly bounded. In our application we consider sections over an affine parameter space and restrict them simultaneously to all infinitesimal neighborhoods. We need the image of this restriction map to be a finite module over the coordinate ring of the parameter space.

All products in this section are over \(\CC\). By a finite module we mean a finitely generated module.

\begin{proposition}\label{prop:image}
Let \(U\) be a quasi-projective variety with an ample line bundle \(H\), and let \(Z_m\subset U\), \(m\geq1\), be closed subschemes. Suppose that there are integers \(r\geq1\) and \(a_0\geq1\) such that for every \(a\geq a_0\),
\begin{align}
 \dim_{\CC} H^q(U,H^{-a})&<\infty &&(q\geq r),\label{eq:upper}\\
 H^q(Z_m,H^{-a}|_{Z_m})&=0 &&(0\leq q<r,\ m\geq1).\label{eq:lower}
\end{align}
Let \(T=\Spec R\) be an affine scheme of finite type over \(\CC\). Set
\[
 V=U\times T,\qquad V_m=Z_m\times T,
 \qquad p:V\longrightarrow U .
\]
For a sheaf \(\FF\) on \(V\), write \(\FF_m\) for its pullback to \(V_m\). If \(\GG\) is a coherent sheaf on \(V\) flat over \(U\), then the map
\begin{equation}\label{eq:rho}
 \rho=(\rho_m)_{m\geq1}:H^0(V,\GG)
 \longrightarrow\prod_{m\geq1}H^0(V_m,\GG_m),
 \qquad s\longmapsto(s|_{V_m})_{m\geq1}
\end{equation}
has a finitely generated image over \(R\). The module structures come from projection to \(T\).
\end{proposition}

\begin{proof}
We seek an \(R\)-linear map \(\delta:H^0(V,\GG)\to M\) to a finite \(R\)-module such that
\(\ker\delta\subseteq\ker\rho_m\) for every \(m\). We construct both \(M\) and \(\delta\) on \(V\) before making any restriction.

\smallskip
\noindent\textit{Step 1. A sequence of presentations.}
Choose a finite affine open cover \(U_1,\dots,U_\ell\) of \(U\) and put \(b=\max\{r,\ell\}\). The projection \(p\) is affine and flat by base change from \(T\to\Spec\CC\). In particular \(p^*H\) is ample \cite[Tag \stag{0892}(2)]{Stacks}. The scheme \(V\) is Noetherian since it is of finite type over a field. Set \(K_0=\GG\). At each step we choose \(a_i\geq a_0\) such that \(K_i\otimes p^*H^{a_i}\) is generated by finitely many global sections. Indeed, all sufficiently large twists are globally generated \cite[Tag \stag{01Q3}(7)]{Stacks}. A finite set of generators suffices since \(K_i\) is coherent and \(V\) is quasi-compact. The chosen sections give a surjection from a finite free sheaf onto this twist. Untwisting the surjection and taking its kernel, we obtain successively the exact sequences
\begin{equation}\label{eq:present}
 0\longrightarrow K_{i+1}\longrightarrow P_i\longrightarrow K_i\longrightarrow0,
 \qquad P_i=(p^*H^{-a_i})^{\oplus e_i},
 \qquad 0\leq i<b ,
\end{equation}
where \(e_i\) is the number of sections chosen. Since the kernel of a morphism of coherent sheaves on a Noetherian scheme is coherent, we may continue the construction up to \(K_b\).

\smallskip
\noindent\textit{Step 2. A finite module in degree \(r\).}
Since \(U\) is separated and \(T\) is affine, the cover of \(V\) by the \(U_j\times T\) has affine intersections. Its \Cech{} complex computes the cohomology of quasi-coherent sheaves \cite[Tag \stag{01XD}]{Stacks}. We use the homotopy equivalent ordered complex \cite[Tags \stag{01FJ} and \stag{01FM}]{Stacks}. It has no terms in degrees \(\geq\ell\), since a cochain of degree \(i\) uses \(i+1\) strictly increasing indices. In Step 1 we took at least as many presentations as there are members of the cover. Hence
\begin{equation}\label{eq:top}
 H^b(V,K_b)=0.
\end{equation}
For a finite intersection \(W\) of the \(U_j\) and a quasi-coherent sheaf \(\FF\) on \(U\), affineness gives
\[
 \Gamma(W\times T,p^*\FF)=\Gamma(W,\FF)\otimes_{\CC}R ,
\]
where \(\Gamma\) denotes sections. These identifications commute with the restriction maps and hence with the alternating sums defining the differentials. Since tensoring over \(\CC\) is exact, taking cohomology of the two \Cech{} complexes gives
\begin{equation}\label{eq:base}
 H^q(V,p^*\FF)\simeq H^q(U,\FF)\otimes_{\CC}R .
\end{equation}
The same calculation applies on \(V_m\) with the induced cover. Since \(Z_m\) is closed in \(U\), each finite intersection in this cover is a closed subscheme of the corresponding affine intersection in the original cover and hence is affine.

By \eqref{eq:upper} and \eqref{eq:base}, for \(r\leq i<b\) the module
\[
 H^i(V,P_i)\simeq H^i(U,H^{-a_i})^{\oplus e_i}\otimes_{\CC}R
\]
is finite over \(R\), since the first factor on the right is finite dimensional. For each of the sequences in \eqref{eq:present}, the long exact cohomology sequence contains the segment
\[
 H^i(V,P_i)\longrightarrow H^i(V,K_i)
 \xrightarrow{\ \partial_i\ } H^{i+1}(V,K_{i+1}).
\]
If the last term is finite, then its submodule \(\im\partial_i\) is finite since \(R\) is Noetherian. By exactness, the kernel of \(\partial_i\) is the image of the first map, hence finite in the above range as a quotient of the first term. Thus the middle term is finite, being an extension of the image of the connecting map by its kernel. Starting with the vanishing in \eqref{eq:top} and descending to \(i=r\), we obtain
\begin{equation}\label{eq:module}
 M=H^r(V,K_r)\quad\text{is finite over }R .
\end{equation}
When \(b=r\), this follows directly from \eqref{eq:top}. Set
\[
 \delta=\partial_{r-1}\circ\cdots\circ\partial_0:
 H^0(V,\GG)\longrightarrow M .
\]
All connecting maps are \(R\)-linear by naturality with respect to multiplication by elements of \(R\).

\smallskip
\noindent\textit{Step 3. Exactness after restriction.}
Flatness over \(U\) means that for every \(v\in V\) the stalk \(\GG_v\) is flat as a module over \(\OO_{U,p(v)}\). Since each \(P_i\) is locally free on \(V\) and \(p\) is flat, \(P_i\) is flat over \(U\). The same holds for \(K_0\) by hypothesis. In each of the short exact sequences \eqref{eq:present}, flatness of the middle term and the quotient implies flatness of the kernel. It follows by induction that every \(K_i\) is flat over \(U\) \cite[Tags \stag{00HL} and \stag{00HM}]{Stacks}.

Fix \(m\) and \(v\in V_m\). Put \(A=\OO_{U,p(v)}\), \(C=\OO_{V,v}\), and let \(J\subset A\) be the ideal of \(Z_m\) at \(p(v)\). By the definition of the fiber product, one has \(\OO_{V_m,v}=C/JC\). For every \(C\)-module \(F\) there are natural identifications
\[
 F\otimes_C(C/JC)\simeq F/JF\simeq F\otimes_A(A/J).
\]
Thus to restrict \eqref{eq:present} and take the stalk at \(v\), it suffices to tensor the stalks over \(A\) with \(A/J\). Since tensoring is right exact, it remains to check injectivity on the left. For this we use the flatness of \(K_{i,v}\) over \(A\) \cite[Tag \stag{00HL}]{Stacks}. Indeed, by the long exact sequence of Tor, the kernel of \(K_{i+1,v}/JK_{i+1,v}\to P_{i,v}/JP_{i,v}\) is the image of \(\Tor_1^A(K_{i,v},A/J)\), which vanishes by flatness. Since the point was arbitrary, we obtain the exact sequence
\begin{equation}\label{eq:presentm}
 0\longrightarrow (K_{i+1})_m\longrightarrow(P_i)_m
 \longrightarrow(K_i)_m\longrightarrow0
\end{equation}
for every \(m\) by restricting the same presentations \eqref{eq:present}.

\smallskip
\noindent\textit{Step 4. A common kernel bound.}
For \(0\leq i<r\), the calculation \eqref{eq:base} on \(V_m\) and assumption \eqref{eq:lower} give
\[
 H^i(V_m,(P_i)_m)
 \simeq H^i(Z_m,H^{-a_i}|_{Z_m})^{\oplus e_i}\otimes_{\CC} R=0.
\]
In the long exact sequence of \eqref{eq:presentm}, the map
\[
 \partial_{i,m}:H^i(V_m,(K_i)_m)
 \longrightarrow H^{i+1}(V_m,(K_{i+1})_m)
\]
has kernel equal to the image of this zero group. Thus each \(\partial_{i,m}\) is injective, as is their composite
\(\delta_m=\partial_{r-1,m}\circ\cdots\circ\partial_{0,m}\).

Let \(j_m:V_m\hookrightarrow V\) be the closed immersion. Pushing \eqref{eq:presentm} forward by \(j_m\) preserves exactness and cohomology. The natural maps \(\FF\to j_{m*}\FF_m\) give a morphism from \eqref{eq:present} to the resulting sequence. By functoriality, the connecting maps commute with restriction. Taking their composites, we obtain the commutative diagram
\begin{equation}\label{eq:square}
 \begin{array}{ccc}
 H^0(V,\GG)&\xrightarrow{\quad\delta\quad}&H^r(V,K_r)\\
 \big\downarrow\rlap{\(\scriptstyle\rho_m\)}&&
 \big\downarrow\rlap{\(\scriptstyle\mathrm{res}_m\)}\\
 H^0(V_m,\GG_m)&\xrightarrow{\quad\delta_m\quad}&H^r(V_m,(K_r)_m).
 \end{array}
\end{equation}
Here \(\mathrm{res}_m\) is restriction in degree \(r\). If \(\delta(s)=0\), the diagram gives
\(\delta_m(\rho_m(s))=\mathrm{res}_m(\delta(s))=0\). By the injectivity of \(\delta_m\), we have \(\rho_m(s)=0\). Since the top row of \eqref{eq:square} is independent of \(m\), we obtain
\begin{equation}\label{eq:kernel}
 \ker\delta\subseteq\bigcap_{m\geq1}\ker\rho_m=\ker\rho .
\end{equation}
Hence \(\delta(s)\mapsto\rho(s)\) is a well-defined surjection
\(\im\delta\twoheadrightarrow\im\rho\). The source is a submodule of the finite module \(M\) in \eqref{eq:module} over the Noetherian ring \(R\). It is therefore finite, and so is its quotient \(\im\rho\).
\end{proof}

\subsection{Why the simultaneous assertion is needed}
For example, take \(R=\CC[t]\), \(B=R[1/t]\), and \(I=(t-1)B\). In \(R/(t-1)^m\) the class of \(t\) is invertible, with inverse \(\sum_{j=0}^{m-1}(1-t)^j\). Localizing at this unit leaves the quotient unchanged. Hence \(B/I^m\simeq R/(t-1)^m\) is finite over \(R\) for every \(m\). The map
\[
 B\longrightarrow\prod_{m\geq1} B/I^m
\]
is injective, since a nonzero Laurent polynomial has finite order of vanishing at \(1\). If its image were finite over \(R\), the preimages of a finite set of generators would generate the source by injectivity. The exponents of \(t\) in these finitely many Laurent polynomials would have a common lower bound. Taking \(R\)-linear combinations preserves this bound, since the coefficients are polynomials. But the source contains powers with arbitrarily negative exponents. Thus finiteness for each \(m\) separately would not suffice for our application of Proposition~\ref{prop:image}.

\section{The graph of the blowup and the proof of the theorem}\label{sec:graph}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume to the contrary that \(Y\cap Z=\varnothing\). Let \(U,r,d,H\) and \(Z_m\) be as in Section~\ref{sec:estimates}. Since the underlying space of \(Z_m\) is \(Z\), the closed immersion \(Z_m\to X\) factors through \(U\). Its base change to this open set therefore identifies \(Z_m\) with a closed subscheme of \(U\). The restriction \(H|_U\) is ample, and Lemma~\ref{lem:F} applied to \(A=H^{-a}\) gives \eqref{eq:upper}. In Section~\ref{sub:uniform} we proved \eqref{eq:V}, which implies \eqref{eq:lower} since \(r\leq d\). We will construct an affine scheme \(T=\Spec R\) and a coherent sheaf \(\GG\) on \(U\times T\) to which Proposition~\ref{prop:image} applies.

\smallskip
\noindent\textit{Step 1. An affine open meeting both \(D\) and \(Z\).}
As in Lemma~\ref{lem:F}, let \(\pi:\wtX\to X\) be the blowup along \(Y\) and let \(D=\pi^{-1}(Y)\). We identify \(\wtX\setminus D\) with \(U\) by \(\pi\). The blowup is projective. To see that it is integral, let \(\Spec A\subset X\) be a nonempty affine open set on which the center is defined by an ideal \(J\). The graded algebra defining the blowup over this open set is
\(\bigoplus_{k\geq0}J^k t^k\subset A[t]\). Since this algebra is a domain, the inverse image of the affine open set is integral. Thus the blowup is reduced. The inverse image of \(U\) is irreducible and meets each of these integral open sets in a nonempty open subset. It is therefore dense in the blowup, so the blowup is irreducible. The divisor \(D=\PP(N_{Y/X}^\vee)\) is nonempty even when \(r=1\).

Choose closed points \(x\in D\) and \(z\in Z\subset U\). Let \(L\) be a sufficiently high power of a very ample line bundle on \(\wtX\) so that \(L\) and \(L(-D)=L\otimes\OO_{\wtX}(-D)\) are both very ample. Choose sections
\[
 s\in H^0(\wtX,L),\qquad t\in H^0(\wtX,L(-D))
\]
that are nonzero at both \(x\) and \(z\) in their respective fibers. For each bundle, evaluation at either point is surjective by very ampleness. The kernels of the two evaluation maps are thus proper linear subspaces, and their union cannot exhaust the space of global sections over \(\CC\).

The tensor product \(L^2(-D)\) of the two very ample bundles is very ample. Let \(T\) be the nonvanishing locus of \(s\otimes t\). In the embedding given by the complete linear system of \(L^2(-D)\), this open set is the intersection of \(\wtX\) with the complement of the hyperplane defined by the section. It is thus closed in an affine space, hence affine. By the choice of the sections, \(T=\Spec R\) contains both \(x\) and \(z\). Since this is a nonempty affine open subset of an integral projective variety, \(R\) is a finitely generated \(\CC\)-algebra and a domain.

Since both sections are nowhere vanishing on \(T\), their ratio \(t/s\) trivializes \(\OO_{\wtX}(-D)\). Let \(\sigma_D\) denote the canonical section of \(\OO_{\wtX}(D)\) with zero divisor \(D\), and set
\begin{equation}\label{eq:f}
 f=\sigma_D\,t/s\in R,\qquad
 B=R[1/f],\qquad T_f=\Spec B.
\end{equation}
In the dual trivialization, \(f\) represents the canonical section and hence has zero scheme \(D\cap T\). In particular, \(f(x)=0\) and \(f(z)\neq0\), so \(f\) is a nonzero nonunit. Taking the complement of the zero scheme, we get \(T_f=T\cap U\). We chose \(t\) to be nonzero in the fibers of \(L(-D)\) at both points. Its image \(\sigma_D t\) as a section of \(L\) vanishes along the divisor and hence at \(x\).

\smallskip
\noindent\textit{Step 2. A graph with two different projections.}
Let \(V=U\times T\), with projections \(p:V\to U\) and \(q:V\to T\). Since \(X\) is separated, the graph morphism
\[
 (\pi|_T,\operatorname{id}_T):T\longrightarrow X\times T
\]
is a closed immersion \cite[Tag \stag{01KS}]{Stacks}. Its base change by \(U\times T\hookrightarrow X\times T\) is therefore a closed immersion
\[
 i:G\hookrightarrow V,\qquad G\simeq T\times_X U=T_f.
\]
Under this identification \(q\circ i\) is the inclusion \(T_f\hookrightarrow T\), and \(p\circ i\) is the open immersion \(T_f\hookrightarrow U\) induced by the isomorphism \(\wtX\setminus D\simeq U\).

Set \(\GG=i_*\OO_G\). This sheaf is coherent because \(i\) is a closed immersion. For \(v=i(w)\) on the graph we have
\[
 \GG_v=\OO_{G,w}\simeq\OO_{U,p(v)}
\]
as \(\OO_{U,p(v)}\)-modules, since \(p\circ i\) is an open immersion. The stalks off the graph are zero. Thus each stalk is free over the corresponding local ring of the base, so \(\GG\) is flat over \(U\). Since \(q\) identifies the graph with a principal open subset of the second factor, we have
\begin{equation}\label{eq:B}
 H^0(V,\GG)=H^0(G,\OO_G)=B
\end{equation}
with precisely the \(R\)-module structure induced by the localization \(R\to B\).

\smallskip
\noindent\textit{Step 3. Identifying restriction at every order.}
Let \(I\subset B\) be the ideal of \(T_f\times_U Z\) in \(T_f\). It is proper since \(z\) belongs to this intersection. For \(V_m=Z_m\times T\) there are natural identifications
\begin{equation}\label{eq:intersection}
 G\times_V V_m
 \simeq G\times_U Z_m
 \simeq T_f\times_U Z_m
 =\Spec(B/I^m).
\end{equation}
The first isomorphism follows from \(V_m=V\times_U Z_m\). The second follows by base change from the description of the first projection on the graph in Step 2. For the last equality, we restrict the ideal sheaf of \(Z_m\) in \(U\), namely \((\II_Z|_U)^m\), to the affine open \(T_f\subset U\). Since restriction commutes with taking powers, we obtain the sheaf associated to \(I^m\).

Moreover, \(\GG_m\) is the direct image of \(\OO_{G\times_V V_m}\) on \(V_m\). Indeed, if \(G\) and \(V_m\) have ideals \(J_1,J_2\), respectively, on an affine open \(\Spec C\subset V\), the pullback is given locally by
\[
 (C/J_1)\otimes_C(C/J_2)\simeq C/(J_1+J_2).
\]
Under this identification, restriction is the quotient map from the coordinate ring of the graph to that of the intersection. Hence \eqref{eq:B} and \eqref{eq:intersection} identify \eqref{eq:rho} with the \(R\)-linear map
\begin{equation}\label{eq:separate}
 B\longrightarrow\prod_{m\geq1}B/I^m,\qquad
 h\longmapsto (h\bmod I^m)_{m\geq1}.
\end{equation}

\smallskip
\noindent\textit{Step 4. Injectivity and the contradiction.}
Let \(\mm_z\) be the maximal ideal of \(z\) in \(B\). If \(h\) belongs to the kernel of \eqref{eq:separate}, then \(h\in I^m\) for every \(m\). Since localization commutes with powers of ideals, we obtain
\[
 h/1\in\bigcap_{m\geq1}(I B_{\mm_z})^m=0 .
\]
The equality follows from Krull's intersection theorem \cite[Tag \stag{00IP}]{Stacks}, since \(B_{\mm_z}\) is a Noetherian local ring and \(I\subseteq\mm_z\). The map \(B\to B_{\mm_z}\) is injective because \(B\) is a domain. Thus \(h=0\). Here we localize a single element belonging to every \(I^m\), so we need not interchange localization with an infinite intersection.

By Proposition~\ref{prop:image}, the image of \eqref{eq:separate} is finite over \(R\). Since this map is injective, the localization \(B=R[1/f]\) in \eqref{eq:f} would itself be finite over \(R\). We could then choose fractions \(b_1/f^{u_1},\ldots,b_e/f^{u_e}\), with \(b_j\in R\) and \(u_j\geq0\), which generate \(B\) as a module. Set \(N=\max_j u_j\). Writing these fractions with a common denominator, we obtain
\[
 B=\sum_{j=1}^e R\,\frac{b_j}{f^{u_j}}
   \subseteq f^{-N}R .
\]
In particular, \(f^{-N-1}=b/f^N\) for some \(b\in R\). Multiplication by \(f^{N+1}\) gives \(1=bf\) in \(B\), hence also in \(R\) since \(R\hookrightarrow B\). Evaluation at \(x\) contradicts \(f(x)=0\). This proves Theorem~\ref{thm:main}.
\end{proof}

\appendix
\section{Simultaneous restriction without flatness}\label{sec:appendix}

The conclusion of Proposition~\ref{prop:image} holds for an arbitrary coherent sheaf \(\GG\) on \(V\). We prove the kernel inclusion \eqref{eq:kernel} directly on cochains, without assuming that the presentations remain exact after restriction.

Keep the notation and hypotheses of Proposition~\ref{prop:image} except for flatness. Steps~1 and~2 of its proof produce the exact sequences \eqref{eq:present}, the finite module \(M\), and the map \(\delta\) for any coherent \(\GG\). Let \(d_0:P_0\to\GG\) be the given surjection. For \(1\leq i<r\), let \(d_i:P_i\to P_{i-1}\) be the composite \(P_i\to K_i\hookrightarrow P_{i-1}\). By exactness, the image of this composite is the kernel of the preceding map. Since the second arrow is injective, the composite has the same kernel as the first arrow. Thus
\[
 d_{i-1}d_i=0,\qquad \ker d_i=K_{i+1},
\]
where the first identity holds for \(i\geq1\) and the second also holds for \(i=0\).

Write \(\check C^j(\FF)\) for the ordered \Cech{} \(j\)-cochains of the product cover in Step~2. The differential \(\partial\) is the alternating sum of the restriction maps, so it commutes with each \(d_i\). Since the intersections are affine, each short exact sequence in \eqref{eq:present} gives a short exact sequence of cochain complexes.

\subsection*{Lifting on the ambient product}
Take \(s\in H^0(V,\GG)\), viewed as a closed zero-cochain. We can choose cochains successively so that
\begin{equation}\label{eq:lifts}
 u_i\in\check C^i(P_i),\qquad d_0u_0=s,\qquad
 d_i u_i=\partial u_{i-1}\quad(1\leq i<r).
\end{equation}
Indeed, exactness on each member of the cover gives the first lift. Since the cochain differential commutes with the given maps, one has \(d_0\partial u_0=\partial s=0\). For \(i\geq2\), applying the differential to the preceding lifting relation gives
\(d_{i-1}\partial u_{i-1}=\partial^2u_{i-2}=0\).
Thus \(\partial u_{i-1}\) takes values in \(K_i\), and exactness on each intersection gives the required lifts along \(P_i\to K_i\). By definition, each connecting homomorphism sends the class of a cocycle to the class of the differential of a lift. Applying these homomorphisms successively, we see that \(\partial u_{r-1}\), viewed as a \(K_r\)-valued cocycle, represents \(\delta(s)\).

Suppose \(\delta(s)=0\). Then the cocycle representing this class is a coboundary, so we can choose a cochain \(w\in\check C^{r-1}(K_r)\) with \(\partial w=\partial u_{r-1}\). Subtract its image in \(\check C^{r-1}(P_{r-1})\) from \(u_{r-1}\). Since the image of \(K_r\) lies in \(\ker d_{r-1}\), the relations \eqref{eq:lifts} still hold. The differentials of the two cochains cancel, and we obtain \(\partial u_{r-1}=0\).

\subsection*{Descending on each closed subscheme}
Restrict the cochains to \(V_m\), denoting their restrictions by bars. We use \(\check C^j\) for cochains of the induced affine cover and \(d_i\) for the induced maps. Restriction commutes with \(\partial\) and preserves compositions. Thus \eqref{eq:lifts} and \(d_{i-1}d_i=0\) still hold even if the restricted sequences are not exact.

We start with \(i=r-1\), for which the adjusted cochain remains closed after restriction. Suppose inductively that \(\bar u_i\) is closed and that \(i\geq1\). By \eqref{eq:lower} and the product calculation \eqref{eq:base}, one has \(H^i(V_m,(P_i)_m)=0\). Since the restricted cover has affine intersections, this vanishing shows that the cocycle is a coboundary. Choose \(v_i\in\check C^{i-1}((P_i)_m)\) with \(\partial v_i=\bar u_i\). Replace \(\bar u_{i-1}\) by \(\bar u_{i-1}'=\bar u_{i-1}-d_i v_i\). Since the induced maps commute with the cochain differential, the restricted lifting relations give
\begin{align*}
 \partial\bar u_{i-1}'&=d_i\bar u_i-d_i\partial v_i=0,\\
 d_{i-1}\bar u_{i-1}'&=d_{i-1}\bar u_{i-1}-d_{i-1}d_i v_i
                      =d_{i-1}\bar u_{i-1}.
\end{align*}
Thus the new cochain is closed and still satisfies the lifting relation needed at the next step. Descending to \(i=1\), we obtain a closed cochain \(\bar u_0\) such that \(d_0\bar u_0=\rho_m(s)\). For \(r=1\) this follows by restricting the adjusted \(u_0\). The same cohomology calculation in degree zero gives \(H^0(V_m,(P_0)_m)=0\). Since a closed zero-cochain is a global section, we have \(\bar u_0=0\) and hence \(\rho_m(s)=0\). This proves \eqref{eq:kernel} for every coherent \(\GG\). Finite generation follows from the quotient argument in Proposition~\ref{prop:image}.

\medskip
\noindent\textbf{AI declaration.}
The author used ChatGPT-6.3 Astra (OpenAI) in exploring the proofs
of the main results. The author also used it to simplify and revise the
proofs, locate references, and help write and edit
the manuscript. The author carefully checked and verified all
mathematical proofs and take full responsibility for the content
and correctness of the paper.


\begin{thebibliography}{99}

\bibitem{Bar87}
D.~Barlet, \emph{\`A propos d'une conjecture de R.~Hartshorne},
J. Reine Angew. Math. \textbf{374} (1987), 214--220.
\doi{10.1515/crll.1987.374.214}

\bibitem{Bar99}
D.~Barlet, \emph{How to use the cycle space in complex geometry},
in \emph{Several Complex Variables} (Berkeley, CA, 1995--1996),
Math. Sci. Res. Inst. Publ. \textbf{37}, Cambridge University Press,
Cambridge, 1999, 25--42.
\href{https://library.slmath.org/books/Book37/files/barlet.pdf}{MSRI}.

\bibitem{BDM94}
D.~Barlet, L.~Doustaing and J.~Magn\'usson,
\emph{La conjecture de R.~Hartshorne pour les hypersurfaces lisses de \(\PP^n\)},
J. Reine Angew. Math. \textbf{457} (1994), 189--202.
\doi{10.1515/crll.1994.457.189}

\bibitem{BPS90}
D.~Barlet, T.~Peternell and M.~Schneider,
\emph{On two conjectures of Hartshorne's},
Math. Ann. \textbf{286} (1990), 13--25.
\doi{10.1007/BF01453563}

\bibitem{FL82}
W.~Fulton and R.~Lazarsfeld, \emph{Positivity and excess intersection},
in \emph{Enumerative Geometry and Classical Algebraic Geometry} (Nice, 1981),
Progr. Math. \textbf{24}, Birkh\"auser Boston, Boston, MA, 1982, 97--105.
\doi{10.1007/978-1-4684-6726-0_5}

\bibitem{Gie71}
D.~Gieseker, \emph{\(P\)-ample bundles and their Chern classes},
Nagoya Math. J. \textbf{43} (1971), 91--116.
\doi{10.1017/S0027763000014380}

\bibitem{Gri69}
P.~A.~Griffiths, \emph{Hermitian differential geometry, Chern classes, and positive vector bundles},
in \emph{Global Analysis} (Papers in Honor of K.~Kodaira),
Princeton Math. Ser. \textbf{29}, Princeton University Press, Princeton, NJ, and University of Tokyo Press, Tokyo, 1969, 185--251.

\bibitem{Hal19}
M.~Halic, \emph{Subvarieties with partially ample normal bundle},
Math. Z. \textbf{293} (2019), 371--382.
\doi{10.1007/s00209-018-2175-1} \arx{1805.06418v1}.

\bibitem{Hal20}
M.~Halic, \emph{Partially ample subvarieties of projective varieties},
Eur. J. Math. \textbf{6} (2020), 400--419.
\doi{10.1007/s40879-019-00325-8} \arx{1805.06926v1}.

\bibitem{Har66}
R.~Hartshorne, \emph{Ample vector bundles},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{29} (1966), 63--94.
\doi{10.1007/BF02684806}

\bibitem{Har68}
R.~Hartshorne, \emph{Cohomological dimension of algebraic varieties},
Ann. of Math. (2) \textbf{88} (1968), 403--450.
\doi{10.2307/1970720}

\bibitem{Har70}
R.~Hartshorne, \emph{Ample Subvarieties of Algebraic Varieties},
notes written in collaboration with C.~Musili,
Lecture Notes in Math. \textbf{156}, Springer-Verlag, Berlin, 1970.
\doi{10.1007/BFb0067839}

\bibitem{Har77}
R.~Hartshorne, \emph{Algebraic Geometry},
Graduate Texts in Math. \textbf{52}, Springer-Verlag, New York, 1977.
\doi{10.1007/978-1-4757-3849-0}

\bibitem{Kod53}
K.~Kodaira, \emph{On a differential-geometric method in the theory of analytic stacks},
Proc. Natl. Acad. Sci. USA \textbf{39} (1953), 1268--1273.
\doi{10.1073/pnas.39.12.1268}

\bibitem{Lau19}
C.-C.~Lau, \emph{On nef subvarieties},
Adv. Math. \textbf{353} (2019), 396--430.
\doi{10.1016/j.aim.2019.07.003} \arx{1609.07797v3}.

\bibitem{Laz04}
R.~Lazarsfeld, \emph{Positivity in Algebraic Geometry II},
Ergeb. Math. Grenzgeb. (3) \textbf{49}, Springer-Verlag, Berlin, 2004.
\doi{10.1007/978-3-642-18810-7}

\bibitem{LSY13}
K.~Liu, X.~Sun and X.~Yang, \emph{Positivity and vanishing theorems for ample vector bundles},
J. Algebraic Geom. \textbf{22} (2013), 303--331.
\doi{10.1090/S1056-3911-2012-00588-8} \arx{1006.1465v3}.

\bibitem{LW26}
K.~Liu and X.~Wan, \emph{Stable ample vector bundles without semipositive Kobayashi curvature},
preprint, 2026. \arx{2609.37309v1}.

\bibitem{Lub80}
M.~L\"ubke, \emph{Beweis einer Vermutung von Hartshorne f\"ur den Fall homogener Mannigfaltigkeiten},
J. Reine Angew. Math. \textbf{316} (1980), 215--220.
\doi{10.1515/crll.1980.316.215}

\bibitem{Man97}
L.~Manivel, \emph{Vanishing theorems for ample vector bundles},
Invent. Math. \textbf{127} (1997), 401--416.
\doi{10.1007/s002220050126} \arx{alg-geom/9603012v1}.

\bibitem{Ott12}
J.~C.~Ottem, \emph{Ample subvarieties and \(q\)-ample divisors},
Adv. Math. \textbf{229} (2012), 2868--2887.
\doi{10.1016/j.aim.2012.02.001} \arx{1105.2500v2}.

\bibitem{Ott16}
J.~C.~Ottem, \emph{On subvarieties with ample normal bundle},
J. Eur. Math. Soc. \textbf{18} (2016), 2459--2468.
\doi{10.4171/JEMS/644}

\bibitem{Pet09}
T.~Peternell, \emph{Submanifolds with ample normal bundles and a conjecture of Hartshorne},
in \emph{Interactions of Classical and Numerical Algebraic Geometry},
Contemp. Math. \textbf{496}, Amer. Math. Soc., Providence, RI, 2009, 317--330.
\doi{10.1090/conm/496/09731} \arx{0804.1023v1}.

\bibitem{Pet12}
T.~Peternell, \emph{Compact subvarieties with ample normal bundles, algebraicity, and cones of cycles},
Michigan Math. J. \textbf{61} (2012), 875--889.
\doi{10.1307/mmj/1353098517} \arx{1106.4433v1}.

\bibitem{Sch84}
M.~Schneider, \emph{Some remarks on vanishing theorems for holomorphic vector bundles},
Math. Z. \textbf{186} (1984), 135--142.
\doi{10.1007/BF01215497}

\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project},
\url{https://stacks.math.columbia.edu/}. Individual tags are linked in the text.

\bibitem{Voi10}
C.~Voisin, \emph{Coniveau 2 complete intersections and effective cones},
Geom. Funct. Anal. \textbf{19} (2010), 1494--1513.
\doi{10.1007/s00039-009-0036-0} \arx{0809.0870v1}.

\bibitem{Wu26}
J.~Wu, \emph{Movable curves and ample normal bundles},
preprint, 2026. \arx{2610.33724v2}.

\end{thebibliography}
\end{document}